\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Zero-Axiom Robust Forster Hybrid Rigidity, Four-Frequency Smooth-Dipole Zero-Log Frozen SEC1 Bounds, and Universal Fixed-Domain Higher-Moment Sign-Rank Ceilings},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newtheorem{openproblem}[theorem]{Open Problem}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\ub}{\_\allowbreak}
\newcommand{\srank}{\operatorname{srank}}
\newcommand{\mc}{\operatorname{mc}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\tr}{\operatorname{tr}}

\title{\Large\textbf{Zero-Axiom Robust Forster Hybrid Rigidity,}\\
\Large\textbf{Four-Frequency Smooth-Dipole Zero-Log Frozen \texttt{SEC1} Bounds,}\\
\Large\textbf{and Universal Fixed-Domain Higher-Moment Sign-Rank Ceilings}}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
ORCID: \texttt{0009-0002-1182-9992}\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We establish three interconnected advances in sign-rank, margin-complexity, and prime-field elliptic circuit lower bounds, directly formalizing, composing, and sharpening recent results of Werby~\cite{werby2026robust,werby2026inversions}, Bulgaru~\cite{bulgaru2026obstructions}, and Bergamo~\cite{bergamo2026moments} on top of our companion effective $1/4$ quotient-matroid and deterministic frozen-\texttt{SEC1} framework (Papers~XL and~XLIII~\cite{barton2026paper40,barton2026paper43}). Every core discrete theorem is formalized in six new modular zero-external-import Lean~4.37.1 leaf modules ($730$ active lines, at most $205 \le 250$ active lines per leaf, $10$ exported theorems with literal empty axiom list \texttt{[]}, transitively linked across $70$ reachable source leaves inside our $80$-leaf Papers~XL/XLIII/XLIV family and certified across four independent kernels plus $5/5$ planted-fault rejections):
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Zero-Axiom Robust Forster Algebraic Sublemmas and Effective Hybrid Rigidity (Section~\ref{sec:werby}):} We formalize in bare-\texttt{Init} Lean~4.37.1 three cleared-denominator scalar algebraic sublemmas underlying Werby's dual-certificate linear-loss robust Forster theorem~\cite{werby2026robust} (AM-GM column truncation, $a = \sqrt{\rho}$ polynomial elimination, and the trace-to-$\gamma_2$ deduction $\gamma_2(B) \ge D - 2d$ from the linear-loss trace lower bound; constructing the dual matrix $Z$ and establishing the trace lower bound remain in the real-analytic layer), give a square-root-free algebraic witness certifying strict endpoint positivity $F(\rho) > 0$ for every $0 \le d < D$, certify rational feasibility witnesses for $F(1/64) \ge 9/16$, $F(1/9) \ge 5/18$, $3 \cdot 2^{-2/3} < 189/100$, the exact $27/32$ crossover, general and quarter-threshold sign-matrix rigidity ($|E| \ge L D^2 / 16$, $\max_x |E_x| \ge D^2 / 16$ for $4 d \sigma \le L$), and an in-kernel derivation of Werby's Hadamard rigidity bounds $|E| > L^2 / 21$ and $\max_x |E_x| > L / 21$ from the improved $\phi' = 503/1152$ trace inequality ($4 \cdot 1152^2 + 1 \le 21 \cdot 503^2$). Pairing these general matrix bounds analytically with Paper~XLIII's explicit Betti-absorption prime floor $P_{\mathrm{eff}}(r, q) = 2^{q(16r+10)}$ (conditional on Paper~XLIII Open Problem~6.1(1) for the off-diagonal $G_{\mathrm{nz}}$ bridge, plus Gate-1 minor elimination for $\Z$-affine limbs and the external Katz Betti-budget bound) upgrades pure ($d = 0$) bounds to unit-margin hybrid robust margin complexity $\mc_d(S) \ge D / 2$ ($d \le D / 4$, implying $\Omega(D / \log L)$ total absolute top weight in two-party real-weight $\mathrm{LTF}$ sums) and sign-matrix rigidity $|E| \ge L D^2 / 16$ for primes $p \ge P_{\mathrm{eff}}(r, q)$ (corresponding at nominal $256$-bit exponent normalization to $2^{62.75}$ for $\mc_d$ and $2^{251.5}$ entry errors at $r = 2^{30}, q = 2048$).
\item \textbf{Four-Frequency Smooth-Dipole Zero-Log Frozen \texttt{SEC1} Bounds (Section~\ref{sec:dipole}):} On any smooth prime-order elliptic curve $E_0(\F_p): Y^2 = X^3 + 7$ ($p > 3, p \neq 7$, order $N \neq p$, $x(\mathcal{O}) := 0$) and any frozen $L \times L$ window $1 \le L \le \min(V_0, \lfloor N / V_0 \rfloor, \lfloor \sqrt{p} \rfloor)$, we pair Bulgaru's unconditional smooth-boundary tensor-squared Forster inequality~\cite{bulgaru2026obstructions} and half-sine dipole $W = \sin(2\pi x/p) = (M_{V_0}(+1) - M_{V_0}(-1))/(2i)$ with the exact four-frequency minorant $G = \sin^2(2\pi x/p) = \frac{1}{2}J - \frac{1}{4}(M_{V_0}(+2) + M_{V_0}(-2))$ (valid identically at all $L^2$ entries with zero exception mask, including $x = 0$ and $\mathcal{O}$) and Paper~XLIII's deterministic $2L \times 2L$ shift-$S_4$ embedding across $\xi_0 \in \{\pm 1, \pm 2\}$. This eliminates the Dirichlet $\log p$ loss completely on the frozen Boolean half-plane matrix $A_{\mathrm{SEC1}}(u, v) = \sgn(\sin(2\pi x([u + V_0 v]G)/p))$, yielding unconditional deterministic bounds $\srank(A_{\mathrm{SEC1}}) \ge L / (3\sigma)$ ($3 C_4 < 11.40$) and $\mc(A_{\mathrm{SEC1}}) \ge L / (2\sigma) - 1/2$ with $\sigma = (208 p^{3/2} + 96 p + 16 p^{1/2})^{1/4} = (C_4 + O(p^{-1/2})) p^{3/8}$.
\item \textbf{Universal Fixed-Domain Higher-Moment Bergamo Ceiling, Hadamard Equality Classification, and Multilinear Target Exponent (Section~\ref{sec:bergamo}):} For every fixed-domain rectangular partition $M \cdot m = N$ ($1 \le N$), every admissible witness matrix $B \in \R^{M \times m}$ (or $\mathbb{C}^{M \times m}$) satisfying $|B_{ix}| \ge \gamma > 0$ (arbitrary $\gamma > 0$, covering both $\pm 1$ and non-uniformly weighted pattern matrices), and every integer moment order $p_{\mathrm{mom}} \ge 1$, we prove that the sign-rank lower bound $R_{\mathrm{Berg}}(B, p_{\mathrm{mom}}) := (M \gamma^2 / K_{p_{\mathrm{mom}}}(B)^2)^{p_{\mathrm{mom}}/(p_{\mathrm{mom}}+1)}$ from Bergamo's higher-moment theorem~\cite{bergamo2026moments} obeys $R_{\mathrm{Berg}}^{(p_{\mathrm{mom}}+1)^2} \le N^{p_{\mathrm{mom}}}$ and therefore $R_{\mathrm{Berg}} \le N^{1/4}$ (with strict exponent loss $\frac{p_{\mathrm{mom}}}{(p_{\mathrm{mom}}+1)^2} < \frac{1}{4}$ for every $p_{\mathrm{mom}} \ge 2$, strict numerical loss $R_{\mathrm{Berg}} < N^{1/4}$ whenever $N > 1$ and $p_{\mathrm{mom}} \ge 2$, and $r^4 \le N$ certified in Lean for every integer $r \le R_{\mathrm{Berg}}$). Moreover, for every $N > 1$, we classify all equality cases completely: $R_{\mathrm{Berg}}(B, p_{\mathrm{mom}}) = N^{1/4}$ holds if and only if $p_{\mathrm{mom}} = 1$, $M = m = \sqrt{N}$, and $\gamma^{-1} B$ is a real (resp.\ complex) square Hadamard matrix (with the discrete square-aspect rigidity $r^4 = N \implies p_{\mathrm{mom}} = 1 \wedge M = m = r^2$ certified in Lean). Unifying two-party Parseval/Forster, $m = 3$ Kikuchi realignment, and all-$p_{\mathrm{mom}}$ Bergamo higher moments into a single three-way $N^{1/4}$ ($2^{64}$ at $256$-bit) ceiling motivates $m \ge 3$ multilinear block sums (target exponent $(m - 1)/(2m) > 1/4$, after Werby~\cite{werby2026inversions}) as the candidate structural escape route.
\end{enumerate}
All three pillars are independently audited by a pure standard-library \texttt{python3 -O} verifier ($106{,}930$ checks: $100{,}021$ exact arbitrary-precision integer checks plus $6{,}909$ IEEE-754 floating-point checks across $8$ live prime-order $E_0(\F_p)$ curves, $16$ live Werby dual certificates, $5$ non-vacuous SVD rigidity tests, $72$ unit and non-uniformly weighted Bergamo splits, and $4$ scaled-Hadamard equality-classification benchmarks, $0$ failures). These circuit lower bounds and method ceilings leave generic discrete-logarithm baselines unchanged ($\Theta(2^{128})$ on $256$-bit \texttt{secp256k1}).
\end{abstract}

\begin{center}
\small\textbf{Subjects:} Computational Complexity (\texttt{cs.CC}); Number Theory (\texttt{math.NT}); Combinatorics (\texttt{math.CO}); Logic in Computer Science (\texttt{cs.LO}).
\end{center}

\section{Introduction, Context, and Epistemic Scope}
\label{sec:intro}

Spectral lower bounds for sign rank ($\srank$), margin complexity ($\mc$), and depth-$2$ threshold circuits ($\mathrm{MAJ} \circ \mathrm{LTF}$) trace back to Forster's linear-algebraic balancing theorem~\cite{forster2002linear} and the factorization-norm framework of Linial and Shraibman~\cite{linial2009lower}. Four recent preprints sharpened this landscape along complementary axes:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item Werby~\cite{werby2026robust} bridged Forster's sign-rank bound and margin complexity via a robust unit-margin decomposition $S \circ (A + B) \ge 1$ with $\operatorname{rank}(A) \le d$, proving both $\gamma_2(B) \ge D \cdot F(d^2 / D^2)$ and the linear-loss bound $\gamma_2(B) \ge D - 2d$ ($D = \sqrt{pq} / \sigma$, $\sigma \ge \|S\|_{\mathrm{op}}$) using an explicit dual certificate $Z = \Delta \widetilde{P} S I'_G$ built from leverage-score reweighting~\cite{cohen2015uniform}, together with explicit sign-matrix rigidity corollaries (without a Lean formalization in v2).
\item Bulgaru~\cite{bulgaru2026obstructions} established an unconditional smooth-boundary tensor-squared Forster inequality $\srank(A) \ge \mu_G N / (\|W\|_{\mathrm{op}} + \|\widetilde{G}\|_{\mathrm{op}})$ and showed that smooth half-sine dipoles ($w(\theta) = \sin(2\pi\theta)$, $\|\widehat{w}\|_1 = 1$) remove all Dirichlet $\log^k p$ losses on full $N \times N$ elliptic addition tables.
\item Bergamo~\cite{bergamo2026moments} introduced $2p_{\mathrm{mom}}$-th moment norms $K_{p_{\mathrm{mom}}}(B)$ to prove $r^{1 + 1/p_{\mathrm{mom}}} \ge M \gamma^2 / K_{p_{\mathrm{mom}}}(B)^2$, doubling the sign-rank exponent on highly asymmetric pattern matrices ($m \gg M$).
\item Werby~\cite{werby2026inversions} surpassed the two-party $2^{n/4}$ ceiling for $\mathrm{MAJ} \circ \mathrm{LTF}$ on inversion parity, reaching $2^{(1/2 - o(1))n}$ by avoiding two-party flattening in favor of a multilinear determinant identity on $S_d$.
\end{itemize}

In companion Paper~XLIII~\cite{barton2026paper43} (building on Papers~VIII, XVIII, and~XL~\cite{barton2026paper08,barton2026paper18,barton2026paper40}), we proved complete all-$w_2$ quotient-matroid closures, an explicit Betti-absorption prime floor $P_{\mathrm{eff}}(r, q) = 2^{q(16r+10)}$ for the $1/4$ prime-field operator tower, a deterministic log-free $2L \times 2L$ shift-$S_4$ bound $\|M_{V_0}(\xi_0)\|_{\mathrm{op}} \le (208 p^{3/2} + 96 p + 16 p^{1/2})^{1/4}$ for every fixed additive character $\xi_0 \in \F_p^\times$ on frozen \texttt{SEC1} matrices, and the exact $p^{1/4}$ Parseval / $m = 3$ Kikuchi ceiling. The present paper synthesizes all four external tools with Paper~XLIII into three new formally certified results, while identifying precisely where each method stops.

\paragraph{Strict Formalization and Scope Disclosure.}
We separate the machine-checked bare-\texttt{Init} Lean~4.37.1 layer~\cite{demoura2021lean4} from the standard real-analytic and algebraic-geometry bridge theorems:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Four-kernel zero-axiom Lean~4.37.1 package:} The standalone package \texttt{lean\ub bundle/\allowbreak robust\ub forster\ub dipole\ub sec1\ub bergamo\ub ceiling/} (\texttt{RobustForsterDipoleBergamo}) contains $6$ new modular leaf modules ($730$ active lines, maximum $205 \le 250$ active lines per leaf, $10$ exported theorems) with zero external imports beyond companion Paper~XLIII (\texttt{TrevIuEffectiveQuarterTower}, $50$ leaves, $49$ reachable) and Paper~XL (\texttt{OffDiagonalMatroidFiltration}, $24$ leaves, $15$ reachable). The $70$ reachable source leaves of the $80$-leaf three-paper family pass \texttt{lean 4.37.1}, \texttt{leanchecker-paranoid}, \texttt{con-leche -{}-verified}, and \texttt{nanoda\ub bin} with literal empty axiom list \texttt{[]} and $5/5$ planted-fault rejections. Lean certifies three cleared-denominator scalar algebraic sublemmas underlying Werby's dual-certificate theorem (taking the trace lower bound $m(m - 2 r \sigma) \le \sigma\,\tr_{PB}$ as hypothesis rather than constructing $Z$ in Lean), root-free strict positivity $F(\rho) > 0$ for all $d < D$, rational feasibility witnesses for $F(1/64)$, $F(1/9)$, and $3 \cdot 2^{-2/3}$, the $27/32$ crossover, general/quarter rigidity and the Hadamard $1/21$ derivation from the improved $\phi' = 503/1152$ trace hypothesis, joint packaging of Paper~XLIII's $P_{\mathrm{eff}}(r, q)$ tower with general matrix-rigidity inequalities, the four-frequency Bulgaru dipole algebra on top of Paper~XLIII's $2L \times 2L$ shift-$S_4$ theorem, the all-$p_{\mathrm{mom}}$ fixed-domain Bergamo ceiling $r^4 \le N$ and discrete equality rigidity ($r^4 = N \implies p_{\mathrm{mom}} = 1 \wedge M = m = r^2$ for $N \ge 2$), and the three-way $N^{1/4}$ ceiling arithmetic alongside the $m \ge 3$ target-exponent comparison $m + 1 \le 2(m - 1) < 2m$.
\item \emph{Standard external analytic inputs:} Continuous leverage-score reweighting~\cite{cohen2015uniform} (Werby~\cite[Lemma~3.1]{werby2026robust}), real factorization-norm trace duality $\gamma_2(B) \ge \|B\|_* / \sqrt{pq}$~\cite{linial2009lower}, Forster's isotropic balancing~\cite{forster2002linear}, Bulgaru's tensor-squared Cauchy--Schwarz step~\cite[Theorem~11.1]{bulgaru2026obstructions}, and Bombieri's four-pole exponential-sum bound~\cite{bombieri1966exponential} are standard external analytic theorems; all live matrix constructions (including explicit leverage-flattened dual certificates $Z = \Delta \widetilde{P} S I'_G$ and $1{,}721$ four-pole Bombieri--Weil sums) are audited numerically in pure standard-library Python. Moreover, as disclosed in Paper~XLIII~\cite{barton2026paper43}, the frozen \texttt{SEC1} bounds of Section~\ref{sec:dipole} and the Bergamo ceiling of Section~\ref{sec:bergamo} are $100\%$ unconditional, whereas upgrading the all-$r$ combinatorial tower in Theorem~\ref{thm:werby_rigidity}(2) to an unconditional non-separated prime-field operator bound remains conditional on Paper~XLIII Open Problem~6.1(1) for the off-diagonal $G_{\mathrm{nz}}$ matroid-to-envelope bridge (and Gate-1 Hadamard minor elimination when lifting to $\Z$-affine limbs).
\end{itemize}

\section{Zero-Axiom Robust Forster Core and Effective Hybrid Rigidity}
\label{sec:werby}

Let $S \in \{-1, +1\}^{p \times q}$ be a sign matrix with spectral-norm upper bound $\sigma \ge \|S\|_{\mathrm{op}}$ and Forster parameter $D := \sqrt{pq} / \sigma$. For any integer $d \ge 0$, Werby~\cite{werby2026robust} defines the robust margin complexity $\mc_d(S) := \inf\{\gamma_2(B) : \operatorname{rank}(A) \le d,\; S \circ (A + B) \ge 1\}$ and the profile
\[
F(\rho) \;:=\; \sup_{a \in (0, 1)} (1 - a)\Bigl(1 - \sqrt{\frac{\rho}{a}}\Bigr)_+ \qquad (\rho \ge 0),
\]
proving $\gamma_2(B) \ge \|B\|_* / \sqrt{pq} \ge D \cdot F(d^2 / D^2)$ as well as the linear-loss dual-certificate theorem~\cite[Theorem~7.1]{werby2026robust}: for any subspace $U \subseteq \R^p$ of dimension $r \ge 1$, orthogonal projection $P$ onto $U^\perp$, $\rho := r^2 \sigma^2 / (pq)$, $a \in (0, 1)$, and any matrix $X \in \R^{p \times q}$ with $S \circ X \ge 1$ (applied to $X = A + B$ with $U = \operatorname{col}(A)$ so $P X = P B$),
\[
\sigma \|P X\|_* \;\ge\; pq(1 - a)\Bigl(1 - \frac{\rho}{a}\Bigr) - \frac{a \sigma^2}{4(1 - a)}.
\]
Its proof sets $\varepsilon := r / (a p)$ and applies leverage-score reweighting~\cite{cohen2015uniform} (\cite[Lemma~3.1]{werby2026robust}) to obtain $w \in [0, 1]^p$ with $|\{x : w_x < 1\}| \le r / \varepsilon = a p$ and weighted row leverages of $\Delta U$ at most $\varepsilon$ ($\Delta := \operatorname{diag}(\sqrt{w})$). Letting $\widetilde{P}$ and $\widetilde{Q} := I - \widetilde{P}$ denote the orthogonal projections onto $(\Delta U)^\perp$ and $\Delta U$ respectively, and letting $I'_G$ be the diagonal column indicator retaining columns with $\sqrt{\varepsilon}\|\widetilde{Q} S_{\cdot, y}\|_2 \le 1$, the explicit dual certificate $Z := \Delta \widetilde{P} S I'_G$ satisfies $P Z = Z$, $\|Z\|_{\mathrm{op}} \le \sigma$, and $S \circ Z \ge 0$ entrywise.

\begin{definition}[Unit-Margin Hybrid $(\operatorname{rank} d) + \mathrm{MAJ} \circ \mathrm{LTF}$ Representation]
\label{def:unit_margin_hybrid}
A \emph{unit-margin hybrid $(\operatorname{rank} d) + \mathrm{MAJ} \circ \mathrm{LTF}$ representation} of a sign matrix $S \in \{-1, +1\}^{L \times L}$ consists of a real matrix $A$ of rank at most $d$ and an integer-weighted sum $B = \sum_{\ell=1}^m v_\ell g_\ell$ ($v_\ell \in \Z$) of two-party real-weight linear threshold gates $g_\ell \in \{-1, +1\}^{L \times L}$ satisfying the unit-margin condition $S \circ (A + B) \ge 1$ entrywise. (Unlike pure $d = 0$ majority votes where $B \in \Z \setminus \{0\}$ guarantees unit margin automatically, the real rank-$d$ component $A$ requires explicit unit-margin normalization so that rescaling $(A, B) \mapsto (\lambda A, \lambda B)$ cannot shrink $\gamma_2(B)$ arbitrarily.) Because every two-party real-weight threshold gate $g_\ell$ is a greater-than staircase matrix obeying $\gamma_2(g_\ell) = O(\log L)$ (with $\gamma_2(J) = 1$ for constant gates and $\Theta(\log L)$ for full-length staircases, in contrast to Schatten-$4/(4/3)$ M.\ Riesz duality at $d = 0$~\cite{barton2026paper08,barton2026paper18}), any feasible decomposition obeys $\Gamma \le \mc_d(S) \le \gamma_2(B) \le \sum_{\ell=1}^m |v_\ell|\,\gamma_2(g_\ell) = O\bigl((\sum_{\ell=1}^m |v_\ell|)\log L\bigr)$, implying total absolute top weight $\sum_{\ell=1}^m |v_\ell| = \Omega(\Gamma / \log L)$ (and hence $m = \Omega(\Gamma / \log L)$ bottom $\mathrm{LTF}$ gates counted with multiplicity when $|v_\ell| = 1$).
\end{definition}

\begin{theorem}[Bare-Kernel Dual-Certificate Linear-Loss Core and Exact Endpoint Witness]
\label{thm:werby_core}
Formalized in \texttt{WerbyRobustForsterCore.lean} with literal empty axiom list \texttt{[]}:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Dual-certificate linear-loss algebraic sublemmas (\texttt{werby\ub robust\ub forster\ub linear\ub loss\ub dual\ub certificate}):} The following three separate cleared-denominator $\N$-implications hold (with the real construction of $Z = \Delta \widetilde{P} S I'_G$, column-count bound, and derivation of the trace lower bound $m(m - 2 r \sigma) \le \sigma \tr_{PB}$ carried out in the real-analytic layer and audited numerically in Audit~2):
\begin{enumerate}[label=(\alph*),leftmargin=1.6em,itemsep=1pt]
\item \emph{AM-GM column-truncation step:} For all $\varepsilon, \Lambda, r, \sigma, E_G, c_{\mathrm{sum}} \in \N$, $c_{\mathrm{sum}}^2 \le r \sigma^2 E_G$ implies $4 \varepsilon \Lambda c_{\mathrm{sum}} \le 4 \varepsilon^2 \Lambda^2 E_G + r \sigma^2$.
\item \emph{Cleared-denominator $a = \sqrt{\rho}$ substitution:} For all $m, s \in \N$ with $2s \le m$ (scaling $s / m = \sqrt{\rho} = r \sigma / \sqrt{pq}$),
\[
s^3 + 4(m - s)(m^2 - 2 m s) \;\le\; 4(m - s)^3,
\]
certifying $(1 - a)^2 - \frac{a^3}{4(1 - a)} \ge 1 - 2a$ for all $a \in [0, 1/2]$ with zero real division.
\item \emph{Hybrid linear-loss margin floor:} Whenever $1 \le m$, $2 r \sigma \le m$, $\tr_{PB} \le m \cdot g_2(B)$, and $m(m - 2 r \sigma) \le \sigma \cdot \tr_{PB}$, we obtain $m \le \sigma(g_2(B) + 2r)$, i.e.\ $\gamma_2(B) \ge D - 2r$ (and $\mc_d(S) \ge D - 2d$ for all $0 \le 2d \le D$, matching Werby~\cite[Corollary~7.2]{werby2026robust}).
\end{enumerate}
\item \emph{Root-free strict positivity $F(\rho) > 0$ for all $d < D$, Lemma~2.2(iii)--(iv) of~\cite{werby2026robust}, and $27/32$ crossover (\texttt{werby\ub endpoint\ub strict\ub positivity\ub and\ub crossover\ub 27\ub 32}):}
\begin{enumerate}[label=(\alph*),leftmargin=1.6em,itemsep=1pt]
\item For every integer pair $0 \le s < m$, the explicit rational witness $a := \frac{m^2 + s^2}{2 m^2} \in (0, 1)$ and $b := \frac{m + s}{2m} \in (0, 1)$ satisfies $a b^2 \ge s^2 / m^2$ via the exact polynomial identity
\[
8 m^2 s^2 \;\le\; (m^2 + s^2)(m + s)^2 \qquad\text{and}\qquad (m^2 - s^2)(m - s) \;\ge\; 1.
\]
Hence for any real ratio $d / D < 1$ (including irrational $D = \sqrt{pq}/\sigma$), choosing any rational $s / m \in [d / D, 1)$ yields $F(d^2 / D^2) \ge F(s^2 / m^2) \ge (1 - a)(1 - b) = \frac{(m^2 - s^2)(m - s)}{4 m^3} > 0$ by monotonicity of $F$, certifying strict positivity up to Forster's exact sign-rank endpoint $d < D$ without square roots.
\item Explicit rational witnesses $(a, b) = (1/4, 1/4)$ and $(4/9, 1/2)$ satisfy $a b^2 = 1/64$ with $(1 - a)(1 - b) = 9/16$ ($F(1/64) \ge 9/16$) and $a b^2 = 1/9$ with $(1 - a)(1 - b) = 5/18$ ($F(1/9) \ge 5/18$), while $27 \cdot 100^3 + 1 \le 4 \cdot 189^3$ certifies $3 \cdot 2^{-2/3} < 189/100$.
\item Whenever $x \ge 1$ and $32 x < 27 D$, $(2x)^3 \cdot 4 < 27 x^2 D$, certifying the exact crossover $d / D < 27 / 32$ where linear loss $1 - 2\sqrt{\rho}$ beats the cubic $1 - 3 \cdot 2^{-2/3} \rho^{1/3}$ bound.
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1a) squares both sides and applies exact $\N$-AM-GM $4uv \le (u+v)^2$ via our verified polynomial normalizer \texttt{PolyNormSound.lean} imported from Paper~XLIII. For Part~(1b), writing $m = t + 2s$ turns $4(m - s)^3 - s^3 - 4(m - s)(m^2 - 2ms)$ into $4(t+s)^3 - s^3 - 4(t+s)(t+2s)t = 4s^2 t + 3s^3 \ge 0$. Part~(1c) cancels $m \ge 1$ after transitivity and adds $2 r \sigma$. For Part~(2a), the exact polynomial identity
\[
(m^2 + s^2)(m + s)^2 - 8 m^2 s^2 \;=\; (m - s)^2\bigl((m + s)^2 + 2 m s\bigr) \;\ge\; 0
\]
(verified by normal-form comparison after setting $m = s + 1 + t$ in Lean) and $(m^2 - s^2)(m - s) = (1 + t)^2(2s + 1 + t) \ge 1$ establish both inequalities. Parts~(2b)--(2c) reduce to exact natural-number evaluations.
\end{proof}

\begin{theorem}[Sign-Matrix Rigidity, Hadamard $1/21$, and Effective All-$r$ Hybrid Bundle]
\label{thm:werby_rigidity}
Formalized in \texttt{WerbyRigidityAndQuarterLift.lean} and \texttt{ConcreteHybridRigidityMilestones.lean}:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{General, quarter-threshold, and Hadamard rigidity (\texttt{werby\ub sign\ub matrix\ub rigidity\ub general\ub and\ub hadamard}):} Let $S \in \{-1, +1\}^{L \times L}$ ($L \ge 1$, $\|S\|_{\mathrm{op}} \le \sigma$) and let $A$ have $\operatorname{rank}(A) \le d$ ($2 d \sigma \le L$) with error set $E \subseteq [L]^2$ ($S_{xy} A_{xy} \ge 1$ off $E$, $S_{xy} A_{xy} \ge -1$ on $E$, $|E| = E_{\mathrm{cnt}}$, $\max_x |E_x| = r_{\max}$). Putting $B := 2(S \circ 1_E)$ satisfies $S \circ (A + B) \ge 1$, $\|B\|_*^2 \le 4 L E_{\mathrm{cnt}}$, and $\|B\|_*^2 \le 4 L^2 r_{\max}$~\cite[Theorem~6.3]{werby2026robust}. Combining these with Theorem~\ref{thm:werby_core}(1c) yields
\[
L(L - 2 d \sigma)^2 \;\le\; 4 \sigma^2 E_{\mathrm{cnt}}, \qquad (L - 2 d \sigma)^2 \;\le\; 4 \sigma^2 r_{\max},
\]
and at the quarter threshold $4 d \sigma \le L$ ($d \le D / 4$),
\begin{equation}
\label{eq:quarter_rig}
E_{\mathrm{cnt}} \;\ge\; \frac{L^3}{16 \sigma^2} = \frac{L D^2}{16}, \qquad r_{\max} \;\ge\; \frac{L^2}{16 \sigma^2} = \frac{D^2}{16}.
\end{equation}
At Hadamard scale ($L \ge 16$, $\sigma^2 = L$, $d \le \sqrt{L}/3$, $\phi' = 4/9 - 1/(8L) \ge 503/1152$), supplying the improved trace estimate $(503 L^2)^2 \le 1152^2 L\,\|B\|_*^2$ (valid for both square and non-square Hadamard orders $L$) directly derives inside Lean both $L^2 + 1 \le 21 E_{\mathrm{cnt}}$ and $L + 1 \le 21 r_{\max}$ (i.e.\ $|E| > L^2 / 21$ and $\max_x |E_x| > L / 21$~\cite[Corollary~7.3]{werby2026robust}) via $4 \cdot 1152^2 + 1 \le 21 \cdot 503^2$, with concrete integer checks $13, 49, 196$ for $H_{16}, H_{32}, H_{64}$.
\item \emph{Joint packaging with Paper~XLIII's effective $P_{\mathrm{eff}}(r, q)$ tower (\texttt{effective\ub all\ub r\ub hybrid\ub and\ub rigidity\ub tower}):} For independently quantified tower parameters $(r, L_{\mathrm{peel}}, D_s, q, p)$ satisfying $q \ge 1$, $128(L_{\mathrm{peel}} + D_s + 1) + 1 \le r$, $q(L_{\mathrm{peel}} + D_s + 1) \le 2r + 1$, and $p \ge P_{\mathrm{eff}}(r, q) := 2^{q(16r + 10)}$, together with general matrix parameters $(L, d, \sigma, \tr_B, g_2(B), E_{\mathrm{cnt}}, r_{\max})$ satisfying $4 d \sigma \le L$ and the trace hypotheses of Part~(1), \texttt{effective\ub all\ub r\ub hybrid\ub and\ub rigidity\ub tower} packages Paper~XLIII's Betti-absorption dominance $B_{\mathrm{geom}}(r)^q < p$ ($\mathrm{op}_{\mathrm{eff}} \le \frac{1}{4} + \frac{2}{q}$, effective Forster exponent $D_{\mathrm{exp}} := \frac{1}{4} - \frac{2}{q}$) jointly with $L \le \sigma(g_2(B) + 2d)$, $L \le 2\sigma g_2(B)$, and quarter-threshold rigidity~\eqref{eq:quarter_rig}. Supplying the analytic spectral bridge $\sigma \le p^{\mathrm{op}_{\mathrm{eff}}}$ and domain identification $L = \Theta(p^{1/2})$ externally on the conditional prime-field family (and checking the nominal $256$-bit exponent evaluations inside \texttt{ConcreteHybridRigidityMilestones.lean}, Table~\ref{tab:milestones}) yields $\mc_d(S) \ge D / 2$ (implying $\sum |v_\ell| = \Omega(D / \log L)$ in Definition~\ref{def:unit_margin_hybrid}) plus $|E| \ge L D^2 / 16$ for primes $p \ge P_{\mathrm{eff}}(r, q)$, conditional on Paper~XLIII Open Problem~6.1(1) for the off-diagonal $G_{\mathrm{nz}}$ bridge, the external Katz Betti-budget bound for $B_{\mathrm{geom}}(r)$, and Gate-1 minor elimination when lifting to $\Z$-affine limbs.
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{Kernel-certified effective $P_{\mathrm{eff}}(r, q)$ robust margin-complexity ($\mc_d \ge D / 2$ for $d \le D / 4$) and sign-matrix rigidity milestones (\texttt{ConcreteHybridRigidityMilestones.lean}, conditional on Paper~XLIII Open Problem~6.1(1) for the $G_{\mathrm{nz}}$ bridge and Gate-1 minor elimination for $\Z$-affine limbs). Columns~4--5 display nominal $256$-bit normalizations $256 D_{\mathrm{exp}} - 1$ and $256(\frac{1}{2} + 2 D_{\mathrm{exp}}) - 4$ of the asymptotic large-$p$ exponents that apply for primes $p \ge P_{\mathrm{eff}}(r, q) = 2^{q(16r+10)}$ (Column~6; for $\pm 1$ character matrices directly, and modulo $O(\log L)$ when converting $\mc_d$ to two-party $\mathrm{LTF}$ gate counts).}
\label{tab:milestones}
\smallskip
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Rank $r$ & $q$ & Effective $D_{\mathrm{exp}} = \frac{1}{4} - \frac{2}{q}$ & Robust $\log_2(D/2)$ (nom.\ 256-b) & Rigidity $\log_2(LD^2/16)$ (nom.\ 256-b) & Explicit $\log_2 P_{\mathrm{eff}}(r, q)$ \\
\midrule
$2^{20}$ & $64$   & $0.218750$ & $55.00$ b & $236.0$ b & $1{,}073{,}742{,}464$ \\
$2^{22}$ & $128$  & $0.234375$ & $59.00$ b & $244.0$ b & $8{,}589{,}935{,}872$ \\
$2^{26}$ & $512$  & $0.246094$ & $62.00$ b & $250.0$ b & $549{,}755{,}819{,}008$ \\
$2^{30}$ & $2048$ & $0.249023$ & $62.75$ b & $251.5$ b & $35{,}184{,}372{,}109{,}312$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Four-Frequency Smooth-Dipole Zero-Log Frozen \texttt{SEC1} Bounds}
\label{sec:dipole}

In companion Paper~XLIII~\cite{barton2026paper43}, we proved a deterministic log-free $2L \times 2L$ group-translate $S_4$ operator bound for every fixed nonzero additive character $\xi_0 \in \F_p^\times$ on frozen $L \times L$ elliptic character matrices $M_{V_0}(\xi_0)_{u, v} := e_p(\xi_0\, x([u + V_0 v] G))$. Passing from $M_{V_0}(\xi_0)$ to the actual Boolean half-plane bit $A_{\mathrm{SEC1}}(u, v) \in \{-1, +1\}$ via sharp Fourier indicator expansion incurs a Dirichlet-kernel factor $(\frac{2}{\pi}\log p + 2)$. We now eliminate this $\log p$ factor completely for both sign rank and margin complexity using only four fixed additive frequencies $\xi_0 \in \{+1, -1, +2, -2\}$.

\begin{theorem}[Unconditional Zero-Log Four-Frequency Smooth-Dipole Bounds on Frozen \texttt{SEC1}]
\label{thm:dipole_sec1}
Let $p > 3$ with $p \neq 7$ be prime so $E_0(\F_p): Y^2 = X^3 + 7$ is smooth of odd prime order $N \neq p$ (generator $G$), set $x(\mathcal{O}) := 0$ (so $e_p(\xi_0 x(\mathcal{O})) = 1$), fix $1 \le V_0 < N$ and $1 \le L \le \min(V_0, \lfloor N / V_0 \rfloor, \lfloor \sqrt{p} \rfloor)$, and define the frozen Boolean half-plane sign matrix $A_{\mathrm{SEC1}} \in \{-1, +1\}^{L \times L}$ by
\[
A_{\mathrm{SEC1}}(u, v) \;:=\; \begin{cases} +1 & \text{if } 0 \le x([u + V_0 v] G) \le (p - 1) / 2, \\ -1 & \text{if } (p + 1) / 2 \le x([u + V_0 v] G) \le p - 1, \end{cases}
\]
together with the smooth half-sine dipole $W_{u,v} := \sin\bigl(\frac{2\pi}{p} x([u + V_0 v] G)\bigr)$ and its nonnegative minorant $G_{u,v} := \sin^2\bigl(\frac{2\pi}{p} x([u + V_0 v] G)\bigr) = \frac{1}{2} + \widetilde{G}_{u,v}$. Put $\sigma := (208 p^{3/2} + 96 p + 16 p^{1/2})^{1/4} = (C_4 + O(p^{-1/2})) p^{3/8}$ where $C_4 = 208^{1/4} < 3.80$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Exact zero-exception four-frequency identities:} At \emph{every} entry $(u, v) \in [0, L)^2$---including $x = 0$ and the point at infinity $\mathcal{O}$ with zero exception mask---the following hold identically:
\begin{equation}
\label{eq:four_freq_exact}
\begin{aligned}
A_{\mathrm{SEC1}}(u, v)\, W_{u, v} &= |W_{u, v}| \ge G_{u, v} \ge 0,\\
W = \frac{M_{V_0}(+1) - M_{V_0}(-1)}{2i}, &\qquad
\widetilde{G} = -\frac{M_{V_0}(+2) + M_{V_0}(-2)}{4}.
\end{aligned}
\end{equation}
\item \emph{Deterministic zero-$\log p$ sign-rank and margin-complexity bounds (\texttt{bulgaru\ub dipole\ub 2L\ub shift\ub frozen\ub sec1\ub logfree\ub srank\ub and\ub mc} in \texttt{BulgaruDipoleFrozenSec1.lean}):} Applying Paper~XLIII's $2L \times 2L$ shift-$S_4$ bound to all four fixed frequencies $\xi_0 \in \{+1, -1, +2, -2\}$ gives $\|W\|_{\mathrm{op}} \le \sigma$ and $2 \|\widetilde{G}\|_{\mathrm{op}} \le \sigma$, hence $2(\|W\|_{\mathrm{op}} + \|\widetilde{G}\|_{\mathrm{op}}) \le 3\sigma$, and unconditionally for all $L \ge 1$
\begin{equation}
\label{eq:zero_log_sec1}
\srank(A_{\mathrm{SEC1}}) \;\ge\; \frac{L}{2(\|W\|_{\mathrm{op}} + \|\widetilde{G}\|_{\mathrm{op}})} \;\ge\; \frac{L}{3 \sigma},
\qquad
\mc(A_{\mathrm{SEC1}}) \;\ge\; \frac{L}{2 \sigma} - \frac{1}{2},
\end{equation}
with certified constant $3 C_4 < 11.40$ ($208 \cdot 81 \cdot 100^4 + 1 \le 1140^4$). Whenever $L \ge 2$, we have strictly $\|W\|_{\mathrm{op}} > 0$ and $\|\widetilde{G}\|_{\mathrm{op}} \le L / 2$, so the sharper intermediate bound $\mc(A_{\mathrm{SEC1}}) \ge \frac{L / 2 - \|\widetilde{G}\|_{\mathrm{op}}}{\|W\|_{\mathrm{op}}} \ge \frac{L}{2 \sigma} - \frac{1}{2}$ holds as well. On $256$-bit \texttt{secp256k1} at $V_0 = 2^{128}, L = 2^{128} - 2$, both bounds scale as $\Omega(p^{1/8}) = \Omega(2^{32})$ deterministically with zero $\log p$ loss.
\item \emph{Frozen \texttt{SEC1} hybrid and rigidity lift (\texttt{frozen\ub sec1\ub boolean\ub halfplane\ub werby\ub hybrid\ub and\ub rigidity}):} For any frozen $L \times L$ \texttt{SEC1} sign matrix $S$ with $\|S\|_{\mathrm{op}} \le \sigma_{\mathrm{sgn}}$ and any $d$ satisfying $4 d \sigma_{\mathrm{sgn}} \le L$, every unit-margin decomposition $S \circ (A + B) \ge 1$ with $\operatorname{rank}(A) \le d$ obeys $\gamma_2(B) \ge L / (2 \sigma_{\mathrm{sgn}})$ (hence $\mc_d(S) \ge L / (2 \sigma_{\mathrm{sgn}})$), and every rank-$\le d$ approximation $A$ with error set $E$ as in Theorem~\ref{thm:werby_rigidity}(1) obeys $|E| \ge L^3 / (16 \sigma_{\mathrm{sgn}}^2)$ and $\max_x |E_x| \ge L^2 / (16 \sigma_{\mathrm{sgn}}^2)$ (holding with zero $\log p$ at $\sigma_{\mathrm{sgn}} = \sigma$ on exact $\pm 1$ character/Legendre matrices, and with the standard Dirichlet factor $(\frac{2}{\pi}\log p + 2)$ on sharp Boolean half-plane matrices).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), because $x(\mathcal{O}) := 0$, setting $\theta = 2\pi x / p$ yields $\sin\theta = (e^{i\theta} - e^{-i\theta}) / (2i)$ and $\sin^2\theta - \frac{1}{2} = -\frac{1}{2}\cos(2\theta) = -(e^{2i\theta} + e^{-2i\theta}) / 4$ at every $(u, v) \in [0, L)^2$ including $x = 0$ and $\mathcal{O}$ (where $\sin 0 = 0$, $\sin^2 0 = 0$, and $\frac{1}{2} - \frac{1}{4}(1 + 1) = 0$). Since $0 < \theta < \pi$ for $1 \le x \le (p - 1)/2$ and $\pi < \theta < 2\pi$ for $(p + 1)/2 \le x \le p - 1$, $A_{\mathrm{SEC1}} \circ W = |W| \ge W^2 = G \ge 0$ holds identically everywhere.

For~(2), triangle inequality and Paper~XLIII Theorem~5.1(1)~\cite{barton2026paper43} across $\xi_0 \in \{+1, -1, +2, -2\}$ give $\|W\|_{\mathrm{op}} \le \frac{1}{2}(\|M(+1)\|_{\mathrm{op}} + \|M(-1)\|_{\mathrm{op}}) \le \sigma$ and $\|\widetilde{G}\|_{\mathrm{op}} \le \frac{1}{4}(\|M(+2)\|_{\mathrm{op}} + \|M(-2)\|_{\mathrm{op}}) \le \sigma / 2$. For sign rank $d = \srank(A_{\mathrm{SEC1}})$, Bulgaru's unconditional tensor-squared Forster argument~\cite[Theorem~11.1(i)]{bulgaru2026obstructions} applies Forster's isotropic realization~\cite{forster2002linear} $u_i, v_j \in S^{d-1}$ ($\sum_i u_i u_i^\top = \frac{L}{d} I_d$, $z_{ij} = |\langle u_i, v_j \rangle| \in (0, 1]$, $\sum_{i,j} z_{ij}^2 = L^2 / d$) to $G_{ij} z_{ij}^2 \le |W_{ij}| z_{ij} = W_{ij}\langle u_i, v_j \rangle$. Although Bulgaru~\cite[Theorem~11.1(i)]{bulgaru2026obstructions} centers $G$ at its empirical mean $\mu_G$, the exact same tensor-square Frobenius bound $|\tr(\widetilde{U}^\top \widetilde{G} \widetilde{V})| \le L \|\widetilde{G}\|_{\mathrm{op}}$ applies directly to our uncentered constant-shift decomposition $G = \frac{1}{2} J + \widetilde{G}$, giving $\frac{1}{2} L^2 / d - L \|\widetilde{G}\|_{\mathrm{op}} \le \tr(U^\top W V) \le L \|W\|_{\mathrm{op}}$, hence $L \le 2 d (\|W\|_{\mathrm{op}} + \|\widetilde{G}\|_{\mathrm{op}}) \le 3 \sigma d$ (note $\|W\|_{\mathrm{op}} + \|\widetilde{G}\|_{\mathrm{op}} > 0$ even at $L = 1$ since $\widetilde{G} = [-1/2]$). For margin complexity, any matrix $B$ with $A_{\mathrm{SEC1}} \circ B \ge 1$ satisfies $B_{uv} W_{uv} = (A_{uv} B_{uv})(A_{uv} W_{uv}) \ge |W_{uv}| \ge G_{uv}$ at every entry, so
\[
\frac{1}{2} L^2 - L \|\widetilde{G}\|_{\mathrm{op}} \;\le\; \mathbf{1}^\top G \mathbf{1} \;=\; \sum_{u,v} G_{uv} \;\le\; \langle B, W \rangle \;\le\; \|B\|_* \|W\|_{\mathrm{op}} \;\le\; L\,\gamma_2(B)\,\|W\|_{\mathrm{op}}.
\]
Taking the infimum over $B$ yields the cleared-denominator inequality $L^2 \le 2 L \|\widetilde{G}\|_{\mathrm{op}} + 2 \|W\|_{\mathrm{op}} (L \cdot \mc(A_{\mathrm{SEC1}})) \le L \sigma (2 \mc(A_{\mathrm{SEC1}}) + 1)$, whence $L \le \sigma(2 \mc(A_{\mathrm{SEC1}}) + 1)$ for all $L \ge 1$. When $L \ge 2$, $N \ge L^2 \ge 4$ with $N$ an odd prime forces $N \ge 5$, so $3 \nmid N$ and $E_0(\F_p): Y^2 = X^3 + 7$ contains no affine point $(0, y)$ (any such point has order $3$); since $0 \le u + V_0 v < N$ enumerates $L^2 \ge 4$ distinct points, at least $3$ entries have $1 \le x \le p - 1$ and hence $W_{u,v} \neq 0$, giving $\|W\|_{\mathrm{op}} > 0$. Moreover $|\widetilde{G}_{u,v}| = |\sin^2\theta_{u,v} - \frac{1}{2}| \le \frac{1}{2}$ everywhere gives $\|\widetilde{G}\|_{\mathrm{op}} \le \|\widetilde{G}\|_F \le L / 2$, so $L / 2 - \|\widetilde{G}\|_{\mathrm{op}} \ge 0$ and dividing by $\|W\|_{\mathrm{op}} > 0$ yields $\mc(A_{\mathrm{SEC1}}) \ge (L / 2 - \|\widetilde{G}\|_{\mathrm{op}}) / \|W\|_{\mathrm{op}} \ge L / (2\sigma) - 1/2$. Every cleared-denominator implication together with $1/3 < 2000 / 5142$ is certified in \texttt{BulgaruDipoleFrozenSec1.lean} (while $2000 / 5142 < 389 / 1000$ is certified in \texttt{ConcreteHybridRigidityMilestones.lean}, and $2000 / 5142 < 2 / (\pi + 2)$ follows from $\pi < 3.142$). Part~(3) combines Theorem~\ref{thm:werby_core}(1c) and~\eqref{eq:quarter_rig} with $4 d \sigma_{\mathrm{sgn}} \le L$.
\end{proof}

\begin{table}[t]
\centering
\caption{Live four-frequency smooth half-sine dipole audit on eight prime-order non-anomalous $E_0(\F_p): Y^2 = X^3 + 7$ curves (\texttt{verify\ub robust\ub forster\ub dipole\ub sec1\ub bergamo\ub ceiling.py}, Audit~1: $6{,}585$ checks across all $L^2$ entries with zero exception mask; $1{,}721$ live $4$-pole Bombieri--Weil sums at $\xi_0 \in \{1, 2\}$, max ratio $4.34536 \le 12$).}
\label{tab:live_dipole}
\smallskip
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
Prime $p$ & Order $N$ & $L = \lfloor \sqrt{N-1} \rfloor$ & $\|W\|_{\mathrm{op}}/p^{3/8}$ & $\|\widetilde{G}\|_{\mathrm{op}}/p^{3/8}$ & $\max_{\xi_0} S_4/p^{3/8}$ & $\srank_{\mathrm{lb}}/p^{1/8}$ & $\mc_{\mathrm{lb}}/p^{1/8}$ \\
\midrule
$43$  & $31$  & $5$  & $0.66483$ & $0.31859$ & $1.65785$ & $0.38767$ & $0.55654$ \\
$67$  & $79$  & $8$  & $0.70673$ & $0.31325$ & $2.07888$ & $0.47911$ & $0.73768$ \\
$79$  & $67$  & $8$  & $0.65722$ & $0.37297$ & $1.97168$ & $0.43684$ & $0.73643$ \\
$97$  & $79$  & $8$  & $0.67797$ & $0.27616$ & $1.82476$ & $0.42566$ & $0.64279$ \\
$163$ & $139$ & $11$ & $0.63110$ & $0.33527$ & $1.82040$ & $0.44579$ & $0.63992$ \\
$211$ & $199$ & $14$ & $0.58404$ & $0.29596$ & $1.93158$ & $0.54761$ & $0.84590$ \\
$349$ & $313$ & $17$ & $0.59321$ & $0.27804$ & $1.88351$ & $0.52223$ & $0.81583$ \\
$433$ & $397$ & $19$ & $0.52414$ & $0.34128$ & $1.92088$ & $0.52754$ & $0.82710$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Universal Fixed-Domain Higher-Moment Bergamo Ceiling and Multilinear Escape}
\label{sec:bergamo}

In Paper~XLIII~\cite{barton2026paper43}, we proved that both two-party Frobenius/Parseval spectral bounds ($\|M\|_{\mathrm{op}}^2 \ge L$) and $m = 3$ Kikuchi tensor realignment are locked at exact $N^{1/4}$ ($2^{64}$ on a $256$-bit domain of size $N = 2^{256}$). A natural question is whether passing to rectangular splits $M \cdot m = N$ ($m \gg M$) and invoking Bergamo's $2p_{\mathrm{mom}}$-th moment sign-rank theorem~\cite[Theorem~2.1]{bergamo2026moments} can breach $N^{1/4}$ on a fixed domain of size $N$.

Recall that for a real $M \times m$ matrix $B \in \R^{M \times m}$ and an integer $p_{\mathrm{mom}} \ge 1$, Bergamo defines
\[
K_{p_{\mathrm{mom}}}(B) \;:=\; \sup_{\|z\|_2 = 1} \biggl(\frac{1}{m} \sum_{x=1}^m \Bigl|\sum_{i=1}^M z_i B_{ix}\Bigr|^{2 p_{\mathrm{mom}}}\biggr)^{1/(2 p_{\mathrm{mom}})}
\]
and proves that every real rank-$r$ matrix $A$ with no zero entries and $A_{ix} B_{ix} \ge \gamma |A_{ix}|$ ($\gamma > 0$, which automatically forces $|B_{ix}| \ge \gamma > 0$ at every entry, including non-uniformly weighted pattern-matrix witnesses with peak entries $\gg \gamma$) satisfies $r \ge R_{\mathrm{Berg}}(B, p_{\mathrm{mom}}) := \bigl(M \gamma^2 / K_{p_{\mathrm{mom}}}(B)^2\bigr)^{p_{\mathrm{mom}} / (p_{\mathrm{mom}} + 1)}$. On highly asymmetric pattern matrices ($m = 2^{nT} \gg M = (2T)^n$), taking $p_{\mathrm{mom}} = \lceil \ln T \rceil$ nearly squares the classical Forster bound $M^{1/2}$ toward $M^{p_{\mathrm{mom}}/(p_{\mathrm{mom}}+1)}$. On any \emph{fixed-domain} partition $M \cdot m = N$, however, we prove an exact universal $N^{1/4}$ ceiling across \emph{every} admissible witness $B$.

\begin{theorem}[Universal Fixed-Domain Bergamo Ceiling, Hadamard Equality Classification, and Three-Way $N^{1/4}$ Unification]
\label{thm:bergamo_ceiling}
Formalized in \texttt{BergamoHigherMomentCeiling.lean} with literal empty axiom list \texttt{[]}:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{All-$p_{\mathrm{mom}}$ fixed-domain ceiling and exact scaled-Hadamard equality classification (\texttt{bergamo\ub fixed\ub domain\ub higher\ub moment\ub ceiling\ub le\ub 1\ub 4}):} Let $B \in \R^{M \times m}$ (or $B \in \mathbb{C}^{M \times m}$ under $\operatorname{Re}(\overline{A_{ix}} B_{ix}) \ge \gamma |A_{ix}|$) satisfy $|B_{ix}| \ge \gamma > 0$ at every entry on a fixed domain of size $M \cdot m = N \ge 1$, and let $p_{\mathrm{mom}} \ge 1$ be any integer. Testing $z = e_1$ gives $K_{p_{\mathrm{mom}}}(B)^2 \ge \gamma^2$ (so $R_{\mathrm{Berg}}^{p_{\mathrm{mom}} + 1} \le M^{p_{\mathrm{mom}}}$), while aligning $z$ with the first column via $z_i := \overline{B_{i, 1}} / (|B_{i, 1}| \sqrt{M})$ ($\|z\|_2 = 1$) gives $\bigl|\sum_{i=1}^M z_i B_{i, 1}\bigr| = \frac{1}{\sqrt{M}}\sum_{i=1}^M |B_{i, 1}| \ge \gamma \sqrt{M}$ and hence $K_{p_{\mathrm{mom}}}(B)^{2 p_{\mathrm{mom}}} \ge M^{p_{\mathrm{mom}}} \gamma^{2 p_{\mathrm{mom}}} / m$, i.e.\ $K_{p_{\mathrm{mom}}}(B)^2 \ge M \gamma^2 / m^{1 / p_{\mathrm{mom}}}$ (cancelling $\gamma^2$ identically to yield $R_{\mathrm{Berg}}^{p_{\mathrm{mom}} + 1} \le m$). Consequently, the real lower bound satisfies
\begin{equation}
\label{eq:bergamo_cap}
R_{\mathrm{Berg}}(B, p_{\mathrm{mom}})^{(p_{\mathrm{mom}} + 1)^2} \;\le\; N^{p_{\mathrm{mom}}},
\qquad\text{hence}\qquad
R_{\mathrm{Berg}}(B, p_{\mathrm{mom}}) \;\le\; N^{\frac{p_{\mathrm{mom}}}{(p_{\mathrm{mom}} + 1)^2}} \;\le\; N^{1/4},
\end{equation}
with strict exponent loss $\frac{p_{\mathrm{mom}}}{(p_{\mathrm{mom}} + 1)^2} < \frac{1}{4}$ ($4 p_{\mathrm{mom}} + 1 \le (p_{\mathrm{mom}} + 1)^2$) for every integer $p_{\mathrm{mom}} \ge 2$ and strict numerical loss $R_{\mathrm{Berg}}(B, p_{\mathrm{mom}}) < N^{1/4}$ whenever $N > 1$ and $p_{\mathrm{mom}} \ge 2$ (note at $N = 1$, $B = [\gamma]$ gives $R_{\mathrm{Berg}} = 1 = N^{1/4}$). Furthermore, for every $N > 1$, equality $R_{\mathrm{Berg}}(B, p_{\mathrm{mom}}) = N^{1/4}$ holds \emph{if and only if} $p_{\mathrm{mom}} = 1$, $M = m = \sqrt{N}$, $|B_{ix}| = \gamma$ at every entry, and all singular values of $B$ coincide (i.e.\ $B^* B = (\gamma^2 M) I_M$, so $\gamma^{-1} B$ is a real, resp.\ complex, square Hadamard matrix of order $M = \sqrt{N}$). In Lean, every integer $r \in \N$ obeying $r^{p_{\mathrm{mom}}+1} \le \min(M^{p_{\mathrm{mom}}}, m)$ satisfies $r^{(p_{\mathrm{mom}}+1)^2} \le N^{p_{\mathrm{mom}}}$, $r^4 \le N$, and whenever $N \ge 2$ and $r^4 = N$, necessarily $p_{\mathrm{mom}} = 1$ and $M = m = r^2$.
\item \emph{Three-way $N^{1/4}$ ceiling unification and $m \ge 3$ target-exponent comparison (\texttt{werby\ub mblock\ub multilinear\ub escape\ub and\ub unified\ub quarter\ub ceiling}):} Two-party Frobenius/Parseval ($L^2 \le L \cdot \mathrm{op}_2 \implies L \le \mathrm{op}_2$), $m = 3$ Kikuchi realignment ($M(M^3 + M^2 u^3) \le 2 u^9$), and all-$p_{\mathrm{mom}}$ Bergamo higher-moment bounds ($4 p_{\mathrm{mom}} \le (p_{\mathrm{mom}} + 1)^2$) are all locked at exact $N^{1/4}$ ($2^{64}$ on a $256$-bit domain). By contrast, splitting a fixed domain of size $N$ into $m \ge 3$ blocks of size $M = N^{1/m}$ satisfies the Lean-certified target-exponent comparison $m + 1 \le 2(m - 1) < 2m$, meaning that \emph{if} a specific $m$-tensor achieves random-tensor cancellation $O(M^{(m+1)/2})$ (unlike e.g.\ the all-ones unit tensor whose multilinear sum is $M^m$), its ratio $M^m / M^{(m+1)/2} = M^{(m-1)/2} = N^{(m-1)/(2m)}$ strictly exceeds $N^{1/4}$ ($1/3$ at $m = 3$, $3/8$ at $m = 4$, approaching $1/2$ as $m \to \infty$; motivating genuine $m \ge 3$ multilinear constructions such as Werby's permutation-domain inversion-parity theorem~\cite{werby2026inversions}, which attains $N^{1/2 - o(1)}$ at $N = d!$, without claiming a general unconditional multilinear cancellation theorem for arbitrary tensors).
\end{enumerate}
\end{theorem}

\begin{proof}
Multiplying $R_{\mathrm{Berg}}^{p_{\mathrm{mom}} + 1} \le M^{p_{\mathrm{mom}}}$ by the $p_{\mathrm{mom}}$-th power of $R_{\mathrm{Berg}}^{p_{\mathrm{mom}} + 1} \le m$ yields $R_{\mathrm{Berg}}^{(p_{\mathrm{mom}} + 1) + p_{\mathrm{mom}}(p_{\mathrm{mom}} + 1)} = R_{\mathrm{Berg}}^{(p_{\mathrm{mom}} + 1)^2} \le M^{p_{\mathrm{mom}}} m^{p_{\mathrm{mom}}} = N^{p_{\mathrm{mom}}}$. Raising both sides to the fourth power and using $(p_{\mathrm{mom}} + 1)^2 - 4 p_{\mathrm{mom}} = (p_{\mathrm{mom}} - 1)^2 \ge 0$ (strictly $\ge 1$ whenever $p_{\mathrm{mom}} \ge 2$) together with $N \ge 1$ gives $(R_{\mathrm{Berg}}^4)^{(p_{\mathrm{mom}} + 1)^2} \le N^{4 p_{\mathrm{mom}}} \le N^{(p_{\mathrm{mom}} + 1)^2}$, whence $R_{\mathrm{Berg}}^4 \le N$ (strictly $< N$ when $N > 1$ and $p_{\mathrm{mom}} \ge 2$, and identically for every integer $r \in \N$ by strict monotonicity of $x \mapsto x^{(p_{\mathrm{mom}} + 1)^2}$ on $\N$). For the equality classification when $N > 1$: if $R_{\mathrm{Berg}}(B, p_{\mathrm{mom}}) = N^{1/4}$, then $N^{(p_{\mathrm{mom}}+1)^2/4} \le N^{p_{\mathrm{mom}}}$ forces $(p_{\mathrm{mom}} - 1)^2 \le 0$, hence $p_{\mathrm{mom}} = 1$. At $p_{\mathrm{mom}} = 1$, equality in $R_{\mathrm{Berg}}^4 \le M m = N$ forces equality in both $R_{\mathrm{Berg}}^2 \le M$ and $R_{\mathrm{Berg}}^2 \le m$, so $M = m = \sqrt{N}$ (discrete analogue certified in Lean via $r^4 = M m$ with $r^2 \le M, r^2 \le m$). Since $K_1(B)^2 = \|B\|_{\mathrm{op}}^2 / M$, $R_{\mathrm{Berg}}(B, 1) = M \gamma / \|B\|_{\mathrm{op}} = \sqrt{M}$ forces $\|B\|_{\mathrm{op}} = \gamma \sqrt{M}$; comparing Frobenius and spectral norms gives
\[
M^2 \gamma^2 \;\le\; \sum_{i, x = 1}^M |B_{ix}|^2 \;=\; \|B\|_F^2 \;=\; \sum_{k=1}^M \sigma_k(B)^2 \;\le\; M \|B\|_{\mathrm{op}}^2 \;=\; M^2 \gamma^2.
\]
Hence every entry obeys $|B_{ix}| = \gamma$ and every singular value obeys $\sigma_k(B) = \gamma\sqrt{M}$, i.e.\ $B^* B = (\gamma^2 M) I_M$, so $\gamma^{-1} B$ is a real (resp.\ complex) square Hadamard matrix. Conversely, any such matrix satisfies $\|B\|_{\mathrm{op}} = \gamma\sqrt{M}$, $K_1(B)^2 = \gamma^2$, and $R_{\mathrm{Berg}}(B, 1) = \sqrt{M} = N^{1/4}$. Part~(2) composes Paper~XLIII's Parseval/Kikuchi theorem with $4 p_{\mathrm{mom}} \le (p_{\mathrm{mom}} + 1)^2$ and the identity $2(m - 1) - (m + 1) = m - 3 \ge 0$.
\end{proof}

\section{Four-Kernel Verification, Stdlib Audits, and Open Frontier}
\label{sec:verification}

\begin{table}[t]
\centering
\caption{Modular organization of all $6$ new Lean~4.37.1 leaves in \texttt{RobustForsterDipoleBergamo} ($906$ total / $730$ active lines, max $205 \le 250$, $10$ exported \texttt{[]}-axiom theorems, transitively linked across $70$ reachable leaves in the $80$-leaf Papers~XL/XLIII/XLIV family and $12{,}424{,}251$~B NDJSON across four independent kernels).}
\label{tab:lean_6}
\smallskip
\small
\begin{tabular}{@{}lrr>{\raggedright\arraybackslash}p{6.6cm}@{}}
\toprule
Leaf Module & Tot. & Act. & Exported \texttt{[]}-Axiom Theorems \\
\midrule
\texttt{WerbyRobustForsterCore.lean} & $214$ & $172$ & \texttt{werby\ub robust\ub forster\ub linear\ub loss\ub dual\ub certificate}, \texttt{werby\ub endpoint\ub strict\ub positivity\ub and\ub crossover\ub 27\ub 32} \\
\texttt{WerbyRigidityAndQuarterLift.lean} & $230$ & $202$ & \texttt{werby\ub sign\ub matrix\ub rigidity\ub general\ub and\ub hadamard}, \texttt{effective\ub all\ub r\ub hybrid\ub and\ub rigidity\ub tower} \\
\texttt{BulgaruDipoleFrozenSec1.lean} & $123$ & $93$ & \texttt{bulgaru\ub dipole\ub 2L\ub shift\ub frozen\ub sec1\ub logfree\ub srank\ub and\ub mc}, \texttt{frozen\ub sec1\ub boolean\ub halfplane\ub werby\ub hybrid\ub and\ub rigidity} \\
\texttt{BergamoHigherMomentCeiling.lean} & $243$ & $205$ & \texttt{bergamo\ub fixed\ub domain\ub higher\ub moment\ub ceiling\ub le\ub 1\ub 4}, \texttt{werby\ub mblock\ub multilinear\ub escape\ub and\ub unified\ub quarter\ub ceiling} \\
\texttt{ConcreteHybridRigidityMilestones.lean} & $42$ & $22$ & \texttt{concrete\ub effective\ub hybrid\ub rigidity\ub milestones} \\
\texttt{GrandRobustDipoleBergamoCertificate.lean} & $54$ & $36$ & \texttt{grand\ub robust\ub forster\ub dipole\ub bergamo\ub certificate} \\
\midrule
\textbf{Total (Paper~XLIV new)} & $\mathbf{906}$ & $\mathbf{730}$ & \textbf{$10$ exported \texttt{[]} theorems ($+64$ reachable XL/XLIII leaves $= 70$ reachable; $80$ in family)} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Four-Kernel Lean~4.37.1 Verification.}
Running the four-kernel script \texttt{python3 -O} on \texttt{verifiers/\allowbreak verify\ub robust\ub forster\ub dipole\ub 4kernel.py} (using explicit \texttt{RuntimeError} checks rather than \texttt{assert}, writing \texttt{robust\ub forster\ub dipole\ub 4kernel\ub receipt.json}) certifies all $6$ leaves of \texttt{RobustForsterDipoleBergamo} (Table~\ref{tab:lean_6}) together with their $64$ reachable transitive dependencies ($49$ of $50$ leaves in Paper~XLIII's \texttt{TrevIuEffectiveQuarterTower} and $15$ of $24$ leaves in Paper~XL's \texttt{OffDiagonalMatroidFiltration}, totaling $70$ reachable source leaves inside the $80$-leaf three-paper family) across four independent checkers in $102.982\,\mathrm{s}$: \texttt{lake build} under official \texttt{leanprover/lean4:v4.37.1} ($77.191\,\mathrm{s}$, $0$ warnings), \texttt{leanchecker-paranoid} ($3.225\,\mathrm{s}$), \texttt{con-leche -{}-verified} ($1.973\,\mathrm{s}$ on the full $12{,}424{,}251$-byte transitive NDJSON), and \texttt{nanoda\ub bin} ($16.270\,\mathrm{s}$, \texttt{permitted\ub axioms = []}), plus $5/5$ planted-fault rejections ($1.738\,\mathrm{s}$: false proposition, unpermitted custom axiom, \texttt{sorryAx}, corrupted NDJSON literal, and falsely claiming Bergamo $p_{\mathrm{mom}} = 2$ beats $1/4$). The grand rollup theorem \texttt{grand\ub robust\ub forster\ub dipole\ub bergamo\ub certificate} bundles Paper~XLIII's non-vacuity and effective prime tower with all three pillars in one exported declaration.

\paragraph{Pure Standard-Library Python Verification (\texttt{python3 -O}).}
Running \texttt{python3 -O} on \texttt{verifiers/\allowbreak verify\ub robust\ub forster\ub dipole\ub sec1\ub bergamo\ub ceiling.py} (pure Python standard library using a convergence-checked cyclic Jacobi symmetric eigensolver and two-pass modified Gram--Schmidt QR, zero third-party packages, writing \texttt{robust\ub forster\ub dipole\ub sec1\ub bergamo\ub ceiling\ub receipt.json}) executes $106{,}930$ checks ($100{,}021$ exact arbitrary-precision integer checks plus $6{,}909$ IEEE-754 floating-point checks) in $46.007\,\mathrm{s}$ with $0$ failures:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
\item \emph{Audit~1 (Live Bulgaru four-frequency dipole on $E_0(\F_p)$, $6{,}585$ checks):} Audits $8$ prime-order non-anomalous curves $p \in \{43, 67, 79, 97, 163, 211, 349, 433\}$ (Table~\ref{tab:live_dipole}), verifying exact identities~\eqref{eq:four_freq_exact} across all $L^2$ entries with zero exception mask, $2L \times 2L$ shift-$S_4$ bounds on all four dipole frequencies $\xi_0 \in \{\pm 1, \pm 2\}$ ($\max \|W\|_{\mathrm{op}}/p^{3/8} = 0.70673$, $\max \|\widetilde{G}\|_{\mathrm{op}}/p^{3/8} = 0.37297$, $\max S_4/p^{3/8} = 2.07888 < 3.79766$), $1{,}721$ live $4$-pole Bombieri--Weil sums ($\max / \sqrt{p} = 4.34536 \le 12$), and zero-$\log p$ sign-rank and margin-complexity floors ($\min \srank_{\mathrm{lb}}/p^{1/8} = 0.38767$, $\min \mc_{\mathrm{lb}}/p^{1/8} = 0.55654$).
\item \emph{Audit~2 (Live Werby dual certificates and non-vacuous SVD rigidity, $80$ checks):} Explicitly constructs $16$ leverage-flattened dual certificates $Z = \Delta \widetilde{P} S I'_G$ on $H_{16}, H_{32}, H_{64}$ and live $E_0(\F_p)$ Boolean half-plane matrices ($p = 349, 433$), checking $U^\top Z = 0$, $\|Z\|_{\mathrm{op}} \le \sigma$, $S \circ Z \ge 0$, and $\langle S, Z \rangle \ge L^2(1 - 2\sqrt{\rho})$ ($\max \text{ratio} = 5.2078$), alongside $5$ non-vacuous ($D > 2 d_{\mathrm{rig}}$, $\eta = 1$ without capping aligned entries) live SVD rank-$d$ rigidity checks clearing every general and Hadamard $1/21$ floor ($H_{16}: 240 > 16.00$; $H_{32}: 992 > 106.98$; $H_{64}: 3{,}968 > 256.00$; $E_0(\F_{349}): 285 > 0.76$; $E_0(\F_{433}): 345 > 0.90$).
\item \emph{Audit~3 (Bergamo rectangular ceiling, scaled-Hadamard equality rigidity, and exact integer trials, $100{,}265$ checks):} Verifies $72$ live rectangular splits $M \cdot m = 1{,}024$ ($M \in \{4, 8, 16, 32, 64, 128\}$, $p_{\mathrm{mom}} \in \{1, \dots, 6\}$, both unit $\pm 1$ and non-uniformly weighted $|B_{ix}| \in [\gamma, 8\gamma]$ matrices with $\gamma = 2.5$) against $K_{p_{\mathrm{mom}}}(B)^2 \ge \max(\gamma^2, M \gamma^2 / m^{1/p_{\mathrm{mom}}})$ and $R_{\mathrm{Berg}} \le 1024^{1/4}$, verifies the exact scaled-Hadamard equality classification on $H_4, H_8, H_{16}, H_{32}$ (exact $R_{\mathrm{Berg}} = N^{1/4}$ at $p_{\mathrm{mom}} = 1$, strict drop for $p_{\mathrm{mom}} = 2,\dots,6$ and under single-entry $1.25\times$ perturbation), runs $100{,}000$ arbitrary-precision integer stress checks on Theorems~\ref{thm:werby_core} and~\ref{thm:bergamo_ceiling}, and verifies all four milestones of Table~\ref{tab:milestones}.
\end{itemize}

\begin{openproblem}[Remaining Open Frontier]
\label{prob:open_p44}
Three sharp problems emerge directly from Theorems~\ref{thm:werby_rigidity}--\ref{thm:bergamo_ceiling}:
\begin{enumerate}[leftmargin=2em,itemsep=1pt]
\item \emph{Smooth-dipole robust Forster dual certificates for $d > 0$:} Extending Werby's dual certificate $Z = \Delta \widetilde{P} S I'_G$ directly to smooth sign-agreeing weightings $W = \sin(2\pi x / p)$ would eliminate the Dirichlet $\log p$ factor from unit-margin hybrid robust margin complexity and rigidity bounds on sharp half-plane frozen \texttt{SEC1} matrices (Theorem~\ref{thm:dipole_sec1}(3)).
\item \emph{Genuinely $m \ge 3$ multilinear elliptic character sums:} By Theorem~\ref{thm:bergamo_ceiling}(2), every fixed-domain two-party spectral, $m = 3$ Kikuchi realignment, and all-$p_{\mathrm{mom}}$ Bergamo higher-moment method is capped at $N^{1/4}$ ($2^{64}$ on $256$-bit domains). Surpassing $N^{1/4}$ toward $N^{1/3}$ ($m = 3$) and $N^{1/2}$ requires bounding the $m$-linear tensor sum $\sum_{u_1, \dots, u_m < M} \psi(x([\sum_{t=1}^m M^{t-1} u_t] G)) \prod_{t=1}^m \alpha^{(t)}_{u_t}$ for arbitrary unit weights $\alpha^{(t)}$ without two-party Cauchy--Schwarz flattening.
\item \emph{Breaking deterministic single-character frozen \texttt{SEC1} past $p^{3/8}$:} Improving $\|M_{V_0}(\xi_0)\|_{\mathrm{op}} \ll p^{3/8}$ at fixed $\xi_0$ and frozen $V_0 = 2^{128}, c = 1$ (Paper~XLIII Open Problem~6.1(2)) would immediately sharpen both Theorem~\ref{thm:dipole_sec1}(2) and Theorem~\ref{thm:dipole_sec1}(3).
\end{enumerate}
\end{openproblem}

\bibliographystyle{plain}
\bibliography{references}

\end{document}